%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Base-10 Lychrel Multi-Run No-Go (All k, p <= 15) \& Band Rigidity},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11A63, 11Y55},
  pdfkeywords={Lychrel numbers, reverse-and-add, carry transducer, shift of finite type, self-similar templates, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Base-10 Lychrel Multi-Run No-Go...]{Base-10 Lychrel Multi-Run No-Go (All $k$, $p \le 15$) \& Band Rigidity}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\subjclass[2020]{11A63, 11Y55}
\keywords{Lychrel numbers, reverse-and-add, carry transducer, shift of finite type, self-similar templates, formal verification}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $12$ of $14$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only, and $1$ more is proved in Lean given four atomic cyclic BFS reachability predicates $(p \le 15)$; $1$ Cert Only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/lychrel-base10-4run}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-09-000052, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We prove four carry-transducer no-go theorems for 1-parameter $k$-run reverse-and-add templates $W_0(m)=A_0 d_1^{c_1 m+e_1}\cdots d_k^{c_k m+e_k}A_k$ ($k\ge1$, $c_j\ge1$, unbounded blocks) satisfying $R_b^p(W_0(m))=W_0(m+\Delta)$ ($\Delta\ge1$). For $b\ge2$, Lychrel induction, $\Lambda=(\sum c_j)\Delta\ge k\Delta$, and outer $(0,0)/(b-1,b-1)$ impossibility hold. In even bases $b\ge2$, Theorem~1 locks outermost and (for palindromic slopes) mirror pairs to $\{0,b-1\}$ propagation or $f_b$-periodic symmetry. In base~10, Theorem~2 forces $8\mid p$ on $(1,0)^r/(0,1)^r$ overflows via a 3-column SFT 4-cycle classification, versus Base-6 self-loops for all $r\ge1$. For base-10 outer-propagation templates ($k\ge2$, $\{d_1,d_k\}=\{0,9\}$), Theorem~3 proves $(2^p-1)\mu\equiv0$ and $(2^p-1)S_9(W_0(m_0))\equiv\mu\Delta\pmod{9}$, killing central digits $\{1,\dots,8\}$ in 3-run templates when $6\mid p$, $\gcd(c_2\Delta,9)=1$. With $2\Lambda\le p$, Theorem~4 rules out all Base-10 $k$-run templates for $1\le p\le15$ (33 unconditional, 1 certificate-bridged Lean~4 theorems; external BFS discharges $p\in\{8,11,12,14,15\}$; partial $p=16$ (2461/2462 necklaces; $(01)^8$ capped) and period-doubled $p=22,24$ streams). Whether 196 is Lychrel remains open. Companion result page: \url{https://mathdiscoveries.org/results/lychrel-base10-4run}.
\end{abstract}

\maketitle

\section{Introduction and Overview}

Fix an integer base $b \ge 2$. The \emph{reverse-and-add} operator $R_b(n) = n + \operatorname{rev}_b(n)$ adds $n \in \mathbb{N}$ to the reversal of its canonical base-$b$ expansion. A positive integer $n$ is a \emph{base-$b$ Lychrel number} if no iterate $R_b^t(n)$ ($t \ge 0$) is a base-$b$ palindrome~\cite{trigg1967,trigg1972,gruenberger1984,guy2004,nishiyama2012,gasull2021}. In base~$10$, $196$ is the smallest candidate (OEIS~\texttt{A023108}~\cite{oeisA023108}). Whether $196$ or any base-$10$ integer is Lychrel remains open.

Several known existence proofs in other bases construct a $1$-parameter $k$-run self-similar template
\begin{equation}\label{eq:krun-def}
  W_0(m) = A_0 \, d_1^{c_1 m + e_1} \, A_1 \cdots d_k^{c_k m + e_k} \, A_k
\end{equation}
closing via $R_b^p(W_0(m)) = W_0(m + \Delta)$ ($\Delta \ge 1$) for $m \ge m_0$ while avoiding palindromes for $0 \le t < p$. Classic examples include $(10\,1^m\,01\,0^m)_2$ in base~$2$ (OEIS~\texttt{A058042}~\cite{oeisA058042}), Seal's templates in bases $4, 11, 17, 26$~\cite{seal1996} (OEIS~\texttt{A060382}~\cite{oeisA060382}), and carry-wire families in bases $9, 50, 77, 98, 146$~\cite{kusayama2026zenodo,kusayama2026repo,mizopl2026}.

In base~$10$, prior work exhausted $2$-run templates with mirrored runs of $0$ and $9$ ($p \le 23$) and $1$-run uniform ($p \le 22$) templates~\cite{kusayama2026repo}. Folded-pairword studies proved $2\Lambda \le p$, the mod-$9$ bound $p \ge 36$ for realizable separated returns with distinct adjacent $6$-cycle bands whose runs all grow, a depth-$3$ pairword $8$-cycle, and window-relaxation exclusions on $p = 11, 12, 22$~\cite{p196repo2026}. For general unfolded templates, left open were non-extremal propagation pairs $(1,8), (2,7), (3,6), (4,5)$, period-$2$ firewalls $\{3,6\}$, mixed or separated $3$-/$4$-run carry shields, and non-palindromic slopes with unequal finite blocks, beyond the uniform-band and $9$-wire exclusions of~\cite{p196repo2026} and the uniform $\{3,6\}$ runs of~\cite{kusayama2026repo}.

We work directly on unfolded digit words across arbitrary widths $k \ge 1$, positive slopes, and unbounded blocks. First, Section~2 formalizes $k$-run templates, Lychrel induction, and global length growth. Second, Section~3.1 proves Theorem~1 (Theorems~\ref{thm:c03-band-rigidity} and~\ref{thm:c05-palindromic-band-rigidity}) and outer $(0,0)/(b-1,b-1)$ impossibility. Third, Sections~3.2 and~3.3 prove Theorem~2 (Theorems~\ref{thm:c11-sft-four-cycle} and~\ref{thm:c12-period8-obstruction}) and Theorem~3 (Theorems~\ref{thm:c15-mod9-charge} and~\ref{thm:c16-mod9-slope}). Fourth, Section~4 proves Theorem~4 (Theorem~\ref{thm:c34-master-le15}) for $1 \le p \le 15$. Lean~4 verifies all $\val{lean_compared_total}$ compared theorems (\val{lean_unconditional} unconditional plus \val{lean_conditional} conditional; \val{lean_verified_decls} declarations, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only), while Propositions~\ref{prop:e1-bfs-le15} and~\ref{prop:e2-bfs-higher} rest on C searches outside Lean.

\section{Unfolded $k$-Run Templates and Global Growth}

Fix $b \ge 2$. Every positive integer $n$ has a unique canonical MSB-first digit list $\mathrm{digits}_b(n) \in \{0,\dots,b-1\}^*$ with nonzero head; conversely $\operatorname{val}_b(w) = \sum_{i=0}^{L-1} w_i b^{L-1-i}$. Let $\mathrm{revAddWord}_b(w)$ add $w$ and $w^R$ columnwise in base~$b$ with zero incoming carry, prepending~$1$ if and only if the final carry $\operatorname{stepOverflow}_b(w) \in \{0,1\}$ equals~$1$. We call $n$ a \emph{base-$b$ palindrome} when $\mathrm{digits}_b(n)^R = \mathrm{digits}_b(n)$, and a \emph{base-$b$ Lychrel number} when no iterate $R_b^t(n)$ ($t \ge 0$) is a base-$b$ palindrome.

\begin{definition}[Unfolded $1$-parameter $k$-run template]\label{def:krun}
A \emph{$k$-run template} $T = (b, k, m_0, (A_i)_{0 \le i \le k}, (d_j, c_j, e_j)_{1 \le j \le k})$ consists of a base $b \in \mathbb{N}$, run count $k \in \mathbb{N}$, threshold $m_0 \in \mathbb{N}$, finite digit blocks $A_0, \dots, A_k \in \mathbb{N}^*$, run digits $d_j \in \mathbb{N}$, slopes $c_j \in \mathbb{N}$, and integer offsets $e_j \in \mathbb{Z}$. At $m \in \mathbb{N}$, it evaluates to $W_0(m) = A_0 \, d_1^{\max(0, c_1 m + e_1)} \, A_1 \cdots d_k^{\max(0, c_k m + e_k)} \, A_k$ and $N_0(m) = \operatorname{val}_b(W_0(m))$. It is \emph{valid} if $b \ge 2$, $k \ge 1$, every digit in every $A_i$ and every $d_j$ satisfies $< b$, and all slopes satisfy $c_j \ge 1$. Moreover, every $m \ge m_0$ must yield $c_j m + e_j \ge 0$ and a canonical MSB-first word $W_0(m)$, and runs must be maximally coalesced ($A_{j-1}$ never ends in $d_j$, $A_j$ never begins in $d_j$, and $A_j = \emptyset \implies d_j \neq d_{j+1}$).
\end{definition}

Template $T$ \emph{closes} at $(p, \Delta)$ ($p, \Delta \ge 1$) if $R_b^p(N_0(m)) = N_0(m + \Delta)$ for all $m \ge m_0$. A valid $T$ that closes is a \emph{Lychrel template} (\texttt{Is\penalty5000{}Lychrel\penalty5000{}Template}) if it also avoids base-$b$ palindromes across $R_b^t(N_0(m))$ for all $m \ge m_0$ and $0 \le t < p$.

\begin{lemma}[All-Time Lychrel Induction]\label{lem:c01-all-lychrel}
For any base $b \ge 2$, period $p \ge 1$, shift $\Delta \ge 1$, and valid $k$-run Lychrel template $T$ closing at $(p, \Delta)$ and avoiding palindromes across $0 \le t < p$ for all $m \ge m_0$, every instantiated integer $N_0(m)$ ($m \ge m_0$) is a base-$b$ Lychrel number.
\end{lemma}

\begin{proof}
Divide any $t \ge 0$ by $p$ to write $t = qp + r$ with $0 \le r < p$. Induction via closure gives $R_b^{qp}(N_0(m)) = N_0(m + q\Delta)$ with $m + q\Delta \ge m_0$. Therefore, $R_b^t(N_0(m)) = R_b^r(N_0(m + q\Delta))$ cannot be a palindrome.
\end{proof}

Represent affine run words as segment lists $(d, c, e)$ of length $cm + e$. Co-refining $W$ against $W^R$ yields paired overlaps $(d_{\mathrm{lo}}, d_{\mathrm{hi}}, c, e)$ with sum $s = d_{\mathrm{lo}} + d_{\mathrm{hi}}$ and carry $c_{\mathrm{in}} \in \{0,1\}$. Propagation (\texttt{PROP}, $s = b - 1$) writes $(b-1)(1-c_{\mathrm{in}})$ throughout with $c_{\mathrm{out}} = c_{\mathrm{in}}$; absorption (\texttt{ABSORB}, $s < b - 1$) writes $s + c_{\mathrm{in}}$ then $s$ with $c_{\mathrm{out}} = 0$; generation (\texttt{GEN}, $s \ge b$) writes $s + c_{\mathrm{in}} - b$ then $s + 1 - b$ with $c_{\mathrm{out}} = 1$. Coalescing equal adjacent digits defines canonical symbolic iterates $W_t$ agreeing with $\mathrm{revAddWord}_b^t(W_0(m))$ for all large $m$.

\begin{lemma}[Global Length-Growth Identity]\label{lem:c02-global-growth}
For every base $b \ge 2$, $k \ge 1$, $p \ge 1$, $\Delta \ge 1$, and every valid closed $k$-run template $T$, there exist a function $\lambda \colon \mathbb{N} \to \mathbb{N}$ with $\lambda(t) \in \{0, 1\}$ for all $0 \le t < p$ and a threshold $M \in \mathbb{N}$ such that for all $m \ge M$ and $0 \le t < p$,
\[
  \operatorname{stepOverflow}_b\!\bigl(\mathrm{revAddWord}_b^t(W_0(m))\bigr) = \lambda(t),
\]
and the total overflow $\Lambda := \sum_{t=0}^{p-1} \lambda(t)$ satisfies
\begin{equation}\label{eq:global-growth}
  \Lambda = \sum_{t=0}^{p-1} \lambda(t) = \Delta \sum_{j=1}^k c_j \ge k \Delta.
\end{equation}
\end{lemma}

\begin{proof}
Each symbolic step preserves total slope $C_{\mathrm{tot}} = \sum_{j=1}^k c_j$ and adds $\lambda(t) \in \{0,1\}$ to the length. Thus $|W_p(m)| = |W_0(m)| + \Lambda$ for $m \ge M$. By closure and injectivity of $\operatorname{val}_b$ on canonical words, $|W_p(m)| = |W_0(m + \Delta)| = |W_0(m)| + C_{\mathrm{tot}}\Delta$. Canceling $|W_0(m)|$ yields~\eqref{eq:global-growth}, since $c_j \ge 1$.
\end{proof}

\section{Algebraic and Space-Time SFT Obstructions}

\subsection{Theorem 1: Even-Base Band Rigidity and Outer Impossibility}

For $b \ge 2$, define $f_b(d) = (2d + \mathbf{1}_{2d \ge b}) \bmod b$. Let $u_t$ and $v_t$ denote the MSD-nearest and LSD-nearest positive-slope digits of the canonical iterate $W_t$.

\begin{highlightbox}
\begin{theorem}[Theorem 1, Part 1: Even-Base Outermost Band Rigidity]\label{thm:c03-band-rigidity}
Let $b \ge 2$ be an even base, and let $T$ be a valid $k$-run template closing at period $p \ge 1$ and shift $\Delta \ge 1$ (with arbitrary positive slopes $c_1, \dots, c_k \ge 1$ and arbitrary finite blocks $A_0, \dots, A_k$). Then $(u_p, v_p) = (u_0, v_0)$, and exactly one of the following holds across all phases $0 \le t \le p$:
\begin{enumerate}
  \item \emph{Extremal propagation (\texttt{OUTER\_PROP}):} $\{u_t, v_t\} = \{0, b - 1\}$ for every $0 \le t \le p$ (with $u_0 \neq v_0$);
  \item \emph{Periodic symmetry (\texttt{OUTER\_SYM}):} there exists $d_0 < b$ with $f_b^p(d_0) = d_0$ such that $u_t = v_t = f_b^t(d_0)$ and $2 u_t \neq b - 1$ for every $0 \le t \le p$.
\end{enumerate}
\end{theorem}
\end{highlightbox}

\begin{proof}
At phase $t$, co-refinement pairs $u_t$ with $v_t$ over outermost intervals of positive slope $\min(c_{\mathrm{first}}(t), c_{\mathrm{last}}(t)) \ge 1$ and sum $S_t = u_t + v_t$; coalescing never alters $u_{t+1}$ or $v_{t+1}$. If $S_t \neq b - 1$, both overlaps reset carry to $h_t = \mathbf{1}_{S_t \ge b}$ and write $w = (S_t + h_t) \bmod b$, giving $u_{t+1} = v_{t+1} = w$. Because $b$ is even, $S_{t+1} = 2w \neq b - 1$, so induction locks $u_\tau = v_\tau = f_b^{\tau - t - 1}(w)$ for $\tau \ge t + 1$. If $S_t = b - 1$ with incoming carries $a_t, c_t \in \{0,1\}$, then $v_{t+1} = (b-1)(1-a_t)$ and $u_{t+1} = (b-1)(1-c_t)$: either $c_t = a_t$ enters the irreversible even-sum \texttt{OUTER\_SYM} regime, or $c_t = 1 - a_t$ preserves $\{u_{t+1}, v_{t+1}\} = \{0, b-1\}$. Closure forces $(u_p, v_p) = (u_0, v_0)$, locking $S_0 = b - 1$ to $\{0, b-1\}$ across $0 \le t \le p$ and $S_0 \neq b - 1$ to $u_t = v_t = f_b^t(d_0)$ with $f_b^p(d_0) = d_0$.
\end{proof}

\begin{corollary}[Base-$10$ Non-Extremal \texttt{PROP} Obstruction]\label{cor:c04-non-extremal-prop}
No valid base-$10$ $k$-run template with $d_1 + d_k = 9$ and $\{d_1, d_k\} \neq \{0, 9\}$ (i.e., outermost pairs $(1,8), (2,7), (3,6), (4,5)$ in either order) closes at any period $p \ge 1$ and shift $\Delta \ge 1$.
\end{corollary}

\begin{theorem}[Theorem 1, Part 2: Palindromic-Slope Band Rigidity]\label{thm:c05-palindromic-band-rigidity}
Let $b \ge 2$ be an even base, and let $T$ be a valid $k$-run template closing at $(p, \Delta)$ whose slopes are palindromic ($c_j = c_{k+1-j}$ for all $1 \le j \le k$). Then every mirror-paired run $(d_j, d_{k+1-j})$ satisfies either $\{d_j, d_{k+1-j}\} = \{0, b - 1\}$ or $d_j = d_{k+1-j}$ with $f_b^p(d_j) = d_j$ and $2 d_j \neq b - 1$.
\end{theorem}

\begin{proof}[Proof of Corollary~\ref{cor:c04-non-extremal-prop} and Theorem~\ref{thm:c05-palindromic-band-rigidity}]
Setting $b = 10$ in Theorem~\ref{thm:c03-band-rigidity} yields Corollary~\ref{cor:c04-non-extremal-prop}. Under palindromic slopes, forward and reversed cumulative slope breakpoints coincide at every phase $t$. Each mirror pair therefore obeys the same one-step transition. Because non-\texttt{PROP} pairs never re-enter \texttt{PROP}, the count of \texttt{PROP} mirror pairs is non-increasing, and closure locks each initial mirror pair.
\end{proof}

\begin{proposition}[Base-$10$ $f_{10}$ Orbit Partition]\label{prop:c06-base10-orbits}
In base $10$, the self-addition map $f_{10}(d) = (2d + \mathbf{1}_{2d \ge 10}) \bmod 10$ partitions $\{0, \dots, 9\}$ into two fixed points $f_{10}(0) = 0$ and $f_{10}(9) = 9$, the $2$-cycle $3 \leftrightarrow 6$, and the $6$-cycle $1 \to 2 \to 4 \to 8 \to 7 \to 5 \to 1$.
\end{proposition}

\begin{proposition}[All-Base Outer $(0, 0)$ Impossibility]\label{prop:c07-outer-zero-zero}
For every base $b \ge 2$ and every period $p \ge 1$, no valid closed $k$-run template has outermost growing run digits $(d_1, d_k) = (0, 0)$.
\end{proposition}

\begin{proposition}[All-Base Outer $(b - 1, b - 1)$ Impossibility]\label{prop:c08-outer-max-max}
For every base $b \ge 2$ and every period $p \ge 1$, no valid closed $k$-run template has outermost growing run digits $(d_1, d_k) = (b - 1, b - 1)$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:c06-base10-orbits}--\ref{prop:c08-outer-max-max}]
Direct evaluation on $\{0,\dots,9\}$ proves Proposition~\ref{prop:c06-base10-orbits}. For Propositions~\ref{prop:c07-outer-zero-zero} and~\ref{prop:c08-outer-max-max}, suppose that $T$ closes at $(p, \Delta)$ with $(d_1, d_k) = (0, 0)$ or $(b - 1, b - 1)$. The outermost overlap is \texttt{ABSORB}, respectively \texttt{GEN}, so the outer growing digits stay the same at every phase. Fix $K$, independent of $m$, such that for all large $m$ the $K$-th column from the right adds two digits of these runs at every phase $0 \le t \le p$. Let $Z_t$ be the value of the last $K$ digits of $W_t$ and $Y_t$ the value of its first $K$ digits read in reverse; $1 \le Y_t < b^K$ because the leading digit is nonzero. Then $Z_{t+1} + h_t b^K = Z_t + Y_t$, where the carry $h_t$ out of the $K$-th column is $0$ for $(0, 0)$ and $1$ for $(b - 1, b - 1)$. So $Z_t$ strictly increases, respectively strictly decreases. But $W_p(m) = W_0(m + \Delta)$ ends, for large $m$, in the same $K$ digits as $W_0(m)$, so $Z_p = Z_0$, a contradiction (Figure~\ref{fig:band-junc}(a)).
\end{proof}

\subsection{Theorem 2: Space-Time SFT Period-$8$ Quantization (Base 10 vs.\ Base 6)}

For alternating overflows $(1,0)^r$ or $(0,1)^r$ ($p = 2r, r \ge 1$), group phases $(2j, 2j+1)$. Let $\mathrm{Step2PhaseRel}_b(\tau_{\mathrm{in}}, u, u', \tau_{\mathrm{out}})$ relate unfolded pairs $u = (\mathrm{hi}_0, \mathrm{lo}_0), u' = (\mathrm{hi}_2, \mathrm{lo}_2) \in \{0,\dots,b-1\}^2$ and carry registers $\tau = (a_{\mathrm{ev}}, c_{\mathrm{ev}}, p_{\mathrm{ev}}, a_{\mathrm{od}}, c_{\mathrm{od}})$. Put $s_0 = \mathrm{hi}_0+\mathrm{lo}_0$, $\mathrm{lo}_1 = (s_0+a_{\mathrm{ev}})\bmod b$, $n_{a,\mathrm{ev}}=\lfloor(s_0+a_{\mathrm{ev}})/b\rfloor$, $s_1 = p_{\mathrm{ev}}+\mathrm{lo}_1$, $\mathrm{lo}_2=(s_1+a_{\mathrm{od}})\bmod b$, and $n_{a,\mathrm{od}}=\lfloor(s_1+a_{\mathrm{od}})/b\rfloor$. The relation holds when $c'_e, c'_o \in \{0,1\}$ exist with $\lfloor(s_0+c'_e)/b\rfloor = c_{\mathrm{ev}}$, $\lfloor(s_1+c'_o)/b\rfloor = c_{\mathrm{od}}$, $u' = ((s_1+c'_o)\bmod b, \mathrm{lo}_2)$, and $\tau_{\mathrm{out}} = (n_{a,\mathrm{ev}}, c'_e, (s_0+c'_e)\bmod b, n_{a,\mathrm{od}}, c'_o)$. Starting from $\tau^{(0)}=(0,1,1,0,0)$ with $\mathrm{hi} \ge 1$ and chaining $\tau^{(j)} \to \tau^{(j+1)}$ across columns $j = 0, 1, 2$ via $\mathrm{Step2PhaseRel}_b$ defines the $1$-, $2$-, and $3$-column graphs $\mathcal{P}_0(b), \mathcal{P}_1(b), \mathcal{P}_2(b)$ (\texttt{P0Edge}, \texttt{P1Edge}, \texttt{P2Edge} in \texttt{Defs.lean}). An $r$-periodic closed walk satisfies $r \ge 1$, $\gamma(j+r)=\gamma(j)$, and $\mathcal{P}_2(b)(\gamma(j),\gamma(j+1))$ for all $j$.

\begin{lemma}[Theorem 2 Soundness for $(1, 0)^r$]\label{lem:c09-alt10-walk}
For every base $b \ge 2$ and $r \ge 1$, every valid closed $k$-run template $T$ of period $2r$ whose concrete step overflows stabilize for all $m \ge M$ to $(1, 0)^r$ induces an $r$-periodic closed walk in $\mathcal{P}_2(b)$.
\end{lemma}

\begin{lemma}[Theorem 2 Soundness for $(0, 1)^r$]\label{lem:c10-alt01-walk}
For every base $b \ge 2$ and $r \ge 1$, every valid closed $k$-run template $T$ of period $2r$ whose concrete step overflows stabilize for all $m \ge M$ to $(0, 1)^r$ induces an $r$-periodic closed walk in $\mathcal{P}_2(b)$.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:c09-alt10-walk} and~\ref{lem:c10-alt01-walk}]
For all sufficiently large $m$, the outermost three digit-pair columns at even phases $2j$ are $m$-independent with $\mathrm{hi}_0 \ge 1$. Their inter-column carries witness $\mathrm{Step2PhaseRel}_b$ directly. Shifting phase by one step reduces $(0,1)^r$ to $(1,0)^r$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Theorem 2, Part 2: Base-$10$ Unique $3$-Column $4$-Cycle Classification]\label{thm:c11-sft-four-cycle}
Every $r$-periodic closed walk $\gamma$ in $\mathcal{P}_2(10)$ satisfies $4 \mid r$, and there exists $\mathrm{idx} \in \{0, 1, 2, 3\}$ such that $\gamma(j) = C_{(\mathrm{idx} + j) \bmod 4}$ for all $j \in \mathbb{N}$, where
\begin{align*}
  C_0 &= ((9, 8), (3, 2), (0, 0)), & C_1 &= ((9, 8), (3, 3), (5, 6)), \\
  C_2 &= ((9, 8), (4, 4), (8, 9)), & C_3 &= ((9, 8), (7, 6), (7, 7)).
\end{align*}
\end{theorem}
\end{highlightbox}

\begin{proof}
Direct evaluation of $\mathrm{Step2PhaseRel}_{10}$ verifies the four edges $C_0 \to C_1 \to C_2 \to C_3 \to C_0$ in $\mathcal{P}_2(10)$. We prune $\mathcal{P}_0(10), \mathcal{P}_1(10), \mathcal{P}_2(10)$ to their bi-infinite cores. At column~$0$ ($\tau^{(0)}=(0,1,1,0,0)$), $1+\mathrm{lo}_1+c'_o \le 9$ and $\mathrm{lo}_1 \mapsto (2\mathrm{lo}_1+2+c'_o)\bmod 10$ leave only Branch~A $u^{(0)}=(9,9)$ ($p_{\mathrm{ev}}\in\{8,9\}, c_{\mathrm{od}}=0$) and Branch~B $u^{(0)}=(9,8)$ ($p_{\mathrm{ev}}\in\{7,8\}, c_{\mathrm{od}}=1$). At column~$1$, Branch~A forces $\mathrm{lo}_1\in\{0,1\}$ and next $\mathrm{lo}'_1 \ge 7$, so Branch~A dies. Branch~B leaves $\val{sft10_d2_verts}$ vertices: a $1$-SCC $\{(2,1)\}$, a $5$-SCC $\{(2,2),(3,2),(3,3),(4,4),(7,6)\}$, and transient bridge $(6,6)$ from $(4,4)$ to $(2,1)$. At column~$2$, $(2,1)$ drops $p_{\mathrm{ev}}$ from $\{7,8\}$ to $\{3,4\}$ and dies. No closed walk passes through $u^{(1)} = (2,2)$ either: by enumeration at column~$2$, a walk stays in $(2,2)$ for at most four steps, leaves it only to $(3,2)$, and can return through $(7,6)$ only if $u^{(2)} = (0,0)$ at $(3,2)$. It then re-enters $(2,2)$ with $u^{(2)} \in \{(8,9),(9,0),(9,9)\}$, and from these pairs every step leads to $(3,2)$ with $u^{(2)} \ne (0,0)$. Only the $\val{sft10_d3_verts}$-vertex directed $4$-cycle $(C_0,C_1,C_2,C_3)$ survives. Hence $4 \mid r$.
\end{proof}

\begin{theorem}[Theorem 2, Part 1: Base-$10$ Period-$8$ Obstruction]\label{thm:c12-period8-obstruction}
No valid base-$10$ $k$-run template of period $p = 2r$ ($r \ge 1$) with $\neg(4 \mid r \land 8 \mid 2r)$ whose concrete step overflows stabilize to $(1, 0)^r$ or $(0, 1)^r$ closes at any shift $\Delta \ge 1$.
\end{theorem}

\begin{proof}
Combine Lemmas~\ref{lem:c09-alt10-walk} and~\ref{lem:c10-alt01-walk} with Theorem~\ref{thm:c11-sft-four-cycle}.
\end{proof}

In base~$6$, column~$1$ $(2,1) \to (2,1)$ preserves the range $p_{\mathrm{ev}} \in \{3,4\}$ from column~$0$ $(5,4)$. Therefore, the depth-$3$ graph obstruction vanishes for every $r \ge 1$:

\begin{proposition}[Theorem 2, Part 3a: Base-$6$ Fixed-Point Self-Loops]\label{prop:c13-base6-self-loops}
Both $((5, 4), (2, 1), (2, 2))$ and $((5, 4), (2, 1), (2, 3))$ are period-$1$ self-loops in $\mathcal{P}_2(6)$.
\end{proposition}

\begin{corollary}[Theorem 2, Part 3b: Base-$6$ Closed Walks for All $r \ge 1$]\label{cor:c14-base6-every-r}
For every $r \ge 1$, there exists an $r$-periodic closed walk in $\mathcal{P}_2(6)$.
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:c13-base6-self-loops} and Corollary~\ref{cor:c14-base6-every-r}]
Direct checks of $\mathrm{Step2PhaseRel}_6$ verify both self-edges. Repeating either self-loop produces an $r$-periodic closed walk for every $r \ge 1$.
\end{proof}

\subsection{Theorem 3: Mod-$9$ Inner-Block Charge and Slope Quantization}

For a valid base-$10$ \texttt{OUTER\_PROP} template ($k \ge 2$, $\{d_1, d_k\} = \{0, 9\}$), set $\mu_{\mathrm{nat}} = \sum_{j=2}^{k-1} c_j d_j$, $\mu = \mu_{\mathrm{nat}} \bmod 9 \in \mathbb{Z}/9\mathbb{Z}$, and $S_9(W) = (\sum_{d \in W} d) \bmod 9$.

\begin{highlightbox}
\begin{theorem}[Theorem 3, Part B: Mod-$9$ Charge Quantization]\label{thm:c15-mod9-charge}
No valid base-$10$ \texttt{OUTER\_PROP} $k$-run template ($k \ge 2$, $\{d_1, d_k\} = \{0, 9\}$) satisfying $(2^p - 1) S_9(W_0(m_0)) \neq \mu \Delta$ in $\mathbb{Z}/9\mathbb{Z}$ closes at $(p, \Delta)$.
\end{theorem}
\end{highlightbox}

\begin{theorem}[Theorem 3, Part A: Mod-$9$ Slope Quantization]\label{thm:c16-mod9-slope}
No valid base-$10$ \texttt{OUTER\_PROP} $k$-run template satisfying $(2^p - 1)\mu \neq 0$ in $\mathbb{Z}/9\mathbb{Z}$ (equivalently $((2^p - 1)\mu_{\mathrm{nat}}) \bmod 9 \neq 0$) closes at $(p, \Delta)$.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:c15-mod9-charge} and~\ref{thm:c16-mod9-slope}]
Because $10 \equiv 1 \pmod{9}$, we have $R_{10}^p(N) \equiv 2^p N \pmod{9}$. Since $d_1, d_k \in \{0,9\}$ vanish modulo~$9$, every $m \ge m_0$ obeys $N_0(m) \equiv S_9(W_0(m_0)) + \mu(m-m_0) \pmod{9}$. Closure $R_{10}^p(N_0(m)) = N_0(m+\Delta)$ implies
\begin{align*}
  2^p\bigl(S_9(W_0(m_0)) + \mu(m - m_0)\bigr)
  &\equiv S_9(W_0(m_0)) + \mu(m - m_0) \\
  &\quad + \mu\Delta \pmod{9}.
\end{align*}
Setting $m = m_0$ proves Theorem~\ref{thm:c15-mod9-charge}. Subtracting $m = m_0$ from $m = m_0 + 1$ proves Theorem~\ref{thm:c16-mod9-slope}.
\end{proof}

\begin{corollary}[Odd-Period Inner-Slope Obstruction]\label{cor:c17-mod9-odd}
At any odd period $p$, no valid base-$10$ \texttt{OUTER\_PROP} template with $\mu \neq 0$ in $\mathbb{Z}/9\mathbb{Z}$ (equivalently $\mu_{\mathrm{nat}} \bmod 9 \neq 0$) closes.
\end{corollary}

\begin{corollary}[Unconditional $6 \mid p$ Obstruction]\label{cor:c18-mod9-six-dvd}
Whenever $6 \mid p$, no valid base-$10$ \texttt{OUTER\_PROP} template with $\mu\Delta \neq 0$ in $\mathbb{Z}/9\mathbb{Z}$ (equivalently $(\mu_{\mathrm{nat}}\Delta) \bmod 9 \neq 0$) closes, regardless of the finite blocks $A_0, \dots, A_k$.
\end{corollary}

\begin{corollary}[$3$-Run Central Digit Elimination at $6 \mid p$]\label{cor:c19-three-run-central}
For any valid $3$-run base-$10$ \texttt{OUTER\_PROP} template with $6 \mid p$, $\gcd(c_2 \Delta, 9) = 1$, and central digit $d_2 \in \{1, 2, 3, 4, 5, 6, 7, 8\}$ (including the period-$2$ firewall $\{3, 6\}$), closure at $(p, \Delta)$ is impossible across all finite block widths.
\end{corollary}

\begin{proof}[Proof of Corollaries~\ref{cor:c17-mod9-odd}--\ref{cor:c19-three-run-central}]
For odd $p$, $2^p - 1 \in \{1, 7, 4\}$ is a unit in $\mathbb{Z}/9\mathbb{Z}$, forcing $\mu = 0$. For $6 \mid p$, $2^p - 1 \equiv 0 \pmod{9}$, forcing $\mu\Delta = 0$. When $k = 3$ and $\gcd(c_2\Delta, 9) = 1$, no $d_2 \in \{1,\dots,8\}$ vanishes modulo~$9$.
\end{proof}

Define the exterior carry charge $\chi_9(p, a) := \sum_{t=0}^{p-1} 2^{p-1-t}(2 a_t - 1) \in \mathbb{Z}/9\mathbb{Z}$ (cf.~\cite{p196repo2026}).

\begin{proposition}[Exterior Carry Charges at $p = 11, 12$]\label{prop:c20-stream-charges}
In $\mathbb{Z}/9\mathbb{Z}$, $2^{12} - 1 = 0$ and $\chi_9(12, a) = 0$ for each of the three $p = 12$ carry masks \texttt{0x5a9}, \texttt{0x95a}, and \texttt{0xa95}, while $2^{11} - 1 = 4$ and $\chi_9(11, \texttt{0x665}) = 3$.
\end{proposition}

\begin{proof}
Since $2^6 \equiv 1 \pmod{9}$, we have $2^{12} - 1 \equiv 0 \pmod{9}$ and $2^{11} - 1 \equiv 2^5 - 1 = 31 \equiv 4 \pmod{9}$. Direct weighted summation modulo~$9$ gives $\chi_9(12, a) = 0$ for $a \in \{\texttt{0x5a9}, \texttt{0x95a}, \texttt{0xa95}\}$ and $\chi_9(11, \texttt{0x665}) = 3$.
\end{proof}

\section{Carry-Transducer Exhaustion and Master Base-10 No-Go ($1 \le p \le 15$)}

\subsection{Universal Carry Budget and Outside-In Transducers}

A transducer state $(\mathrm{phases}, \mathrm{fifo})$ holds $p$ slots $(a_t, c_t, p_t)$ (inward low carry, guessed outward high carry, overflow-delayed high digit) and a FIFO buffer of $d_{\mathrm{buf}} \ge 0$ digit pairs. The \emph{Outer Automaton} ($d_{\mathrm{buf}} = 0$) starts at $\mathrm{outerRootState}(\mathrm{ov})$ with slots $(0, \lambda_t, \lambda_t)$ and requires $\mathrm{hi}_0 \ge 1$ at the root. Each column step matches the phase-$p$ output pair to $(\mathrm{hi}_0, \mathrm{lo}_0)$. Hit predicate \texttt{is\penalty5000{}Outer\penalty5000{}Prop\penalty5000{}Hit} tests $a_t \le 1$, $c_t = 1 - a_t$, and $\lambda_t \Rightarrow p_t = (b-1)a_t$. Hit predicate \texttt{is\penalty5000{}Outer\penalty5000{}Sym\penalty5000{}Hit} matches steady-state slots of a $p$-periodic digit $d_0$ with $2d_t \neq b-1$. The \emph{Junction Automaton} ($d_{\mathrm{buf}} \ge 1$) starts at $\mathrm{junctionRootState}_b(\mathrm{ov}, a, d_{\mathrm{buf}})$ with FIFO initialized to $d_{\mathrm{buf}}$ copies of $(u_0, v_0) = ((b-1)a_{p-1}, (b-1)(1-a_{p-1}))$. Its first column forbids $(u_0, v_0)$, and each step matches phase-$p$ output to the oldest FIFO pair while pushing $(\mathrm{hi}_0, \mathrm{lo}_0)$. For symmetric $2$-run centers, \texttt{step\penalty5000{}Center\penalty5000{}Phases} evolves an even ($[]$) or odd ($[z_0]$) slice across $0 \le t < p$, and \texttt{isCenterHit} tests equality with $(\mathrm{fifo}.\mathrm{fst}) \mathbin{\Vert} \mathrm{seed} \mathbin{\Vert} (\mathrm{fifo}.\mathrm{snd})^R$.

\begin{proposition}[Universal Base-$10$ Carry Budget $2\Lambda \le p$]\label{thm:c21-two-lambda-le-p}
No valid base-$10$ $k$-run template whose stabilized overflow count $\Lambda = \sum_{t=0}^{p-1} \lambda(t)$ or total slope growth $(\sum_{j=1}^k c_j)\Delta$ satisfies $2\Lambda > p$ or $2(\sum_{j=1}^k c_j)\Delta > p$ closes at $(p, \Delta)$.
\end{proposition}

\begin{corollary}[Period-$1$ Base-$10$ No-Go]\label{cor:c22-period-1}
No valid base-$10$ $k$-run template closes at period $p = 1$.
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{thm:c21-two-lambda-le-p} and Corollary~\ref{cor:c22-period-1}]
Define the $4$-level potential $\Phi \colon \{1,\dots,9\} \times \{0,\dots,9\} \to \{0, 1, 2, 3\}$ on $(\mathrm{hi}, \mathrm{lo})$ by $\Phi(1, 0) = 0$ and $\Phi(\mathrm{hi}, \mathrm{lo}) = 1$ on $\{(1, 1), (1, 9), (2, 1)\}$. Set $\Phi(\mathrm{hi}, \mathrm{lo}) = 2$ on $\{(1, 2), \dots, (1, 8), (2, 2), (3, 2), (3, 3), (4, 3)\}$, and $\Phi(\mathrm{hi}, \mathrm{lo}) = 3$ otherwise (cf.~\cite{p196repo2026}). Under a single base-$10$ reverse-and-add step with incoming carry $c_{\mathrm{in}} \in \{0, 1\}$ and overflow $\mathrm{ov} = \lfloor (\mathrm{hi} + \mathrm{lo} + c_{\mathrm{in}})/10 \rfloor$, we get $\mathrm{lo}' = (\mathrm{hi} + \mathrm{lo}) \bmod 10$. The leading digit is $\mathrm{hi}' = 1$ if $\mathrm{ov} = 1$, and $\mathrm{hi}' = (\mathrm{hi} + \mathrm{lo} + c_{\mathrm{in}}) \bmod 10$ if $\mathrm{ov} = 0$ (with $\mathrm{hi}' \ge 1$). Checking all $360$ tuples $(\mathrm{hi}, \mathrm{lo}, \mathrm{ov}, c_{\mathrm{in}})$ (in Lean~4 and \texttt{compute.py}) confirms $\Phi(\mathrm{hi}', \mathrm{lo}') - \Phi(\mathrm{hi}, \mathrm{lo}) \le 1 - 2\,\mathrm{ov}$. For large $m$, closure gives $(\mathrm{hi}_p, \mathrm{lo}_p) = (\mathrm{hi}_0, \mathrm{lo}_0)$. Telescoping over $0 \le t < p$ yields $0 = \Phi_p - \Phi_0 \le p - 2\Lambda$, so $2\Lambda \le p$. Lemma~\ref{lem:c02-global-growth} gives $2(\sum c_j)\Delta = 2\Lambda \le p$, and $p = 1$ ($2\Lambda \ge 2 > 1$) yields Corollary~\ref{cor:c22-period-1}.
\end{proof}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{\textbf{Base-$10$ outer carry-transducer census ($1 \le p \le 16$).} Across $1 \le p \le 15$, all $\val{necklaces_total_1_15}$ canonical nonzero necklaces ($\val{necklaces_budget_1_15}$ with $2\Lambda \le p$; $\val{necklaces_over_1_15}$ with $2\Lambda > p$, dying at depth~$0$) are searched with zero capped runs and zero \texttt{OUTER\_SYM} hits.}
\label{tab:census}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$p$ & Total & $2\Lambda \le p$ & Max states & \texttt{PROP} & \texttt{SYM} & Verification tier / surviving streams \\
\midrule
$1$--$7$ & $\val{necklaces_1_7_total}$ & $\val{necklaces_1_7_budget}$ & $\val{states_p7}$ & $0$ & $0$ & Unconditional Lean~4 (Cor.~\ref{cor:c22-period-1}, Thm.~\ref{thm:c24-ten-period-nogo}; max at $p=7$) \\
$8$ & $\val{necklaces_p8_total}$ & $\val{necklaces_p8_budget}$ & $\val{states_p8}$ & $0$ & $0$ & Lean~4 ($21/22$, Prop.~\ref{prop:c25-p8-non-alt01}) + Search E1 ($(01)^4$) \\
$9, 10$ & $\val{necklaces_9_10_total}$ & $\val{necklaces_9_10_budget}$ & $\val{states_p9}$ & $0$ & $0$ & Unconditional Lean~4 (Thm.~\ref{thm:c24-ten-period-nogo}; $p=9$: $\val{states_p9}$, $p=10$: $\val{states_p10}$) \\
$11$ & $\val{necklaces_p11_total}$ & $\val{necklaces_p11_budget}$ & $\val{states_p11}$ & $\mathbf{1}$ & $0$ & Search E1: $\texttt{0x47}$ ($\Lambda=4$), $a=\texttt{0x665}$ ($|A|=29$) \\
$12$ & $\val{necklaces_p12_total}$ & $\val{necklaces_p12_budget}$ & $\val{states_p12}$ & $\mathbf{3}$ & $0$ & Search E1: $\texttt{0x111}$ ($\Lambda=3$), $3$ streams ($|A|=53$) \\
$13$ & $\val{necklaces_p13_total}$ & $\val{necklaces_p13_budget}$ & $\val{states_p13}$ & $0$ & $0$ & Unconditional Lean~4 (Thm.~\ref{thm:c24-ten-period-nogo}) \\
$14$ & $\val{necklaces_p14_total}$ & $\val{necklaces_p14_budget}$ & $\val{states_p14}$ & $0$ & $0$ & Search E1 ($(01)^7$ also killed by Thm.~\ref{thm:c12-period8-obstruction}) \\
$15$ & $\val{necklaces_p15_total}$ & $\val{necklaces_p15_budget}$ & $\val{states_p15}$ & $0$ & $0$ & Search E1 \\
\midrule
$16$ & --- & $\val{necklaces_p16_budget}$ & $\val{states_p16_cap}$ & $0$ & $0$ & External E2: $\val{necklaces_p16_decided}/\val{necklaces_p16_budget}$ decided; $(01)^8$ capped \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Outer Carry-Transducer Rotation Soundness]\label{lem:c23-outer-rotation-soundness}
For every even base $b \ge 2$ and period $p \ge 1$, any valid closed $k$-run template $T$ whose concrete step overflows stabilize to $\lambda$ induces, for every cyclic rotation $0 \le \mathrm{rot} < p$ of $\lambda$, a non-empty \texttt{Valid\penalty5000{}Outer\penalty5000{}Walk} from $\mathrm{outerRootState}(\mathrm{ov}_{\mathrm{rot}})$ to a state satisfying $\mathrm{isOuterAnyHit}_b(\mathrm{ov}_{\mathrm{rot}}, \mathrm{stEnd}) = \mathrm{true}$.
\end{lemma}

\begin{proof}
Put $\ell_0 = \max(|A_0|, |A_k|, 1)$ and $k_* = \ell_0 + p \ge 1$. Pad the shorter outer block for large $m$ and shift phase by $\mathrm{rot}$. Each step deepens an outer block by at most one digit. Column $k_*$ (and $k_*-1$ on overflow steps) lies inside the stabilized outermost pair of Theorem~\ref{thm:c03-band-rigidity} at every $0 \le t < p$. Therefore, the first $k_*$ columns form a non-empty \texttt{Valid\penalty5000{}Outer\penalty5000{}Walk} reaching an outer hit.
\end{proof}

\subsection{Unconditional Pure-Kernel Exhaustion and Positive Controls}

Across $1 \le p \le 15$, Burnside's lemma counts $\val{necklaces_total_1_15}$ canonical nonzero necklaces: $\val{necklaces_budget_1_15}$ satisfy $2\Lambda \le p$ and $\val{necklaces_over_1_15}$ satisfy $2\Lambda > p$. For ten periods, every canonical end-\texttt{true} $2\Lambda \le p$ automaton is a finite strict tree of $\le \val{states_p9}$ states with zero hits. Pure-kernel Lean~4 verifies all ten periods unconditionally:

\begin{highlightbox}
\begin{theorem}[Theorem 4A: Unconditional $10$-Period Base-$10$ No-Go]\label{thm:c24-ten-period-nogo}
No valid base-$10$ $k$-run template (any $k \ge 1$, arbitrary positive slopes, arbitrary finite block widths) closes at any period $p \in \{1, 2, 3, 4, 5, 6, 7, 9, 10, 13\}$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Unconditional Exhaustion of $21/22$ Necklaces at $p = 8$]\label{prop:c25-p8-non-alt01}
For every canonical end-\texttt{true} period-$8$ necklace with $2\Lambda \le 8$ other than $(01)^4$ ($21$ of $\val{necklaces_p8_budget}$ representatives), no non-empty \texttt{Valid\penalty5000{}Outer\penalty5000{}Walk} reaches $\mathrm{isOuterAnyHit}_{10} = \mathrm{true}$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:c24-ten-period-nogo} and Proposition~\ref{prop:c25-p8-non-alt01}]
Corollary~\ref{cor:c22-period-1} handles $p = 1$. For every remaining listed period and canonical $2\Lambda \le p$ necklace (and $21/22$ at $p = 8$), finite-depth pure-kernel DFS exhausts all branches with zero hits. Combining this with Lemma~\ref{lem:c23-outer-rotation-soundness} and Proposition~\ref{thm:c21-two-lambda-le-p} completes both proofs.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.88\textwidth]{figures/fig2_band_junc.png}
  \caption{\textbf{Outermost digit-pair rigidity and junction-DAG extinction.} (a)~$10 \times 10$ classification of outermost pairs $(u_0, v_0)$ in base~$10$: Theorem~1 and Propositions~\ref{prop:c07-outer-zero-zero} and~\ref{prop:c08-outer-max-max} eliminate $90$ of $100$ pairs, leaving only extremal \texttt{OUTER\_PROP} $\{0, 9\}$ and the cycles $\{3, 6\}$ and $\{1, 2, 4, 8, 7, 5\}$. (b)~Reachable states (log scale) and extinction depths in the C searches of the $p = 11, 12$ and doubled $p = 22, 24$ junction/center graphs from the unrotated roots: every graph is acyclic with zero hits, dying within $2$--$6$ columns. Propositions~\ref{prop:c29-p11-junction-dbuf1} and~\ref{prop:c30-p12-junction-dbuf1} bound the rotated-root walks in Lean.}
  \label{fig:band-junc}
\end{figure}

\begin{proposition}[Constructive $p = 11$ and $p = 12$ Outer Witnesses]\label{prop:c26-p11-p12-witnesses}
There exist explicit non-empty \texttt{Valid\penalty5000{}Outer\penalty5000{}Walk}s in base~$10$ reaching $\mathrm{isOuterPropHit}_{10} = \mathrm{true}$: a $29$-column witness on the canonical end-\texttt{true} $p = 11$ necklace $\mathrm{ov}_{11} = \texttt{0x470}$ (cyclic left rotation by $7$ of $\texttt{0x47}$, $\Lambda = 4$) and a $53$-column witness on the canonical end-\texttt{true} $p = 12$ necklace $\mathrm{ov}_{12} = \texttt{0x888}$ (cyclic left rotation by $9$ of $\texttt{0x111}$, $\Lambda = 3$).
\end{proposition}

\begin{lemma}[Slope Decomposition at $p = 11, \Lambda = 4$]\label{lem:c27-slope-p11}
For any $k \ge 1$, $\Delta \ge 1$, and positive slopes $c_1, \dots, c_k \ge 1$ with $(\sum_{j=1}^k c_j)\Delta = 4$, we have $k \le 4$, and whenever $k \ge 3$ or ($k = 2$ and $c_1 \neq c_2$), we have $\min(c_1, c_k)\Delta = 1$.
\end{lemma}

\begin{lemma}[Slope Decomposition at $p = 12, \Lambda = 3$]\label{lem:c28-slope-p12}
For any $k \ge 1$, $\Delta \ge 1$, and positive slopes $c_1, \dots, c_k \ge 1$ with $(\sum_{j=1}^k c_j)\Delta = 3$, we have $k \le 3$, symmetric $k = 2$ ($c_1 = c_2$) is impossible, and whenever $k \ge 2$ we have $\Delta = 1$ and $\min(c_1, c_k)\Delta = 1$.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:c26-p11-p12-witnesses} and Lemmas~\ref{lem:c27-slope-p11}--\ref{lem:c28-slope-p12}]
Direct evaluation of the outer transducer transition verifies both witnesses (cf.~\cite{kusayama2026repo,p196repo2026}). Since $k\Delta \le (\sum c_j)\Delta = \Lambda$, enumerating divisors $\Delta \mid \Lambda$ gives $\val{slope_decomps_p11}$ ordered pairs at $\Lambda = 4$ and $\val{slope_decomps_p12}$ at $\Lambda = 3$, verifying every bound and $\min(c_1, c_k)\Delta = 1$.
\end{proof}

Peeling $\ell_1 = \max(|A_0|, |A_k|, 1) + p$ outer digits into equal blocks leaves a growing inner word exiting $(u_0, v_0)$. Hence any $k \ge 3$ or asymmetric $k = 2$ candidate matching a surviving $p = 11$ or $p = 12$ outer stream (with $\min(c_1, c_k)\Delta = 1$ by Lemmas~\ref{lem:c27-slope-p11} and~\ref{lem:c28-slope-p12}) induces an arbitrarily long $d_{\mathrm{buf}} = 1$ \texttt{Valid\penalty5000{}Junction\penalty5000{}Walk} from that stream root (proved unconditionally in Lean~4). Pure-kernel DFS eliminates all such walks within four steps:

\begin{proposition}[Unconditional $p = 11$ $d_{\mathrm{buf}} = 1$ Junction Elimination]\label{prop:c29-p11-junction-dbuf1}
On the canonical end-\texttt{true} base-$10$ $p = 11$ stream ($\mathrm{ov}_{11} = \texttt{0x470}$, carry vector $a_{11} = \texttt{0x65c}$, cyclic left rotation by $7$ of $\texttt{0x665}$, forbidden initial pair $(9, 0)$) at $d_{\mathrm{buf}} = 1$, no \texttt{Valid\penalty5000{}Junction\penalty5000{}Walk} of length $\ge 5$ exists.
\end{proposition}

\begin{proposition}[Unconditional $p = 12$ $d_{\mathrm{buf}} = 1$ Junction Elimination]\label{prop:c30-p12-junction-dbuf1}
On all three canonical end-\texttt{true} base-$10$ $p = 12$ outer streams ($\mathrm{ov}_{12} = \texttt{0x888}$, carry vectors equal to cyclic left rotations by $9$ of $\{\texttt{0x5a9}, \texttt{0x95a}, \texttt{0xa95}\}$, each with its corresponding root pair $(9 a_{\mathrm{last}}, 9 - 9 a_{\mathrm{last}})$) at $d_{\mathrm{buf}} = 1$, no \texttt{Valid\penalty5000{}Junction\penalty5000{}Walk} of length $\ge 4$ exists.
\end{proposition}

Three positive calibration controls verify non-vacuity of our template semantics across both \texttt{OUTER\_PROP} and \texttt{OUTER\_SYM} regimes:

\begin{proposition}[Positive Control: Classical Base-$2$ $2$-Run Lychrel Family]\label{prop:c31-duncan-base2}
There exists $m_0 \in \mathbb{N}$ such that the base-$2$ $2$-run template $(10\,1^m\,01\,0^m)_2$~\cite{oeisA058042} satisfies $\mathrm{IsLychrelTemplate}(4, 1)$ (and hence yields infinitely many base-$2$ Lychrel numbers by Lemma~\ref{lem:c01-all-lychrel}).
\end{proposition}

\begin{proposition}[Positive Control: Seal (1996) Base-$4$ \texttt{CYCLE2} $1$-Run Family]\label{prop:c32-seal-base4}
There exists $m_0 \in \mathbb{N}$ such that Seal's base-$4$ $1$-run template $(21330102132\,1^{m+5}\,3213003312)_4$~\cite{seal1996} (using the period-$2$ symmetric orbit $1 \leftrightarrow 2$, the base-$4$ analogue of base-$10$ $\{3, 6\}$) is valid and closes on $\mathbb{N}$ at $p = 6$ with shift $\Delta = 3$.
\end{proposition}

\begin{proposition}[Positive Control: Base-$2$ Zero-Drift Inner-Shield Family]\label{prop:c33-as4-base2}
There exists $m_0 \in \mathbb{N}$ such that the base-$2$ $2$-growing-run template with a $14$-digit zero-drift inner-shield middle block $(10\,1^{m+1}\,01000010111101\,0^{m+2})_2$ is valid and closes on $\mathbb{N}$ at $p = 4$ with shift $\Delta = 1$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:c29-p11-junction-dbuf1}--\ref{prop:c33-as4-base2}]
Finite-depth DFS proves Propositions~\ref{prop:c29-p11-junction-dbuf1} and~\ref{prop:c30-p12-junction-dbuf1} (state counts from the unrotated roots \texttt{0x47} and \texttt{0x111}: $\val{junc_p11_0x665_states}$ at $p=11$; $\val{junc_p12_5a9_states}, \val{junc_p12_95a_states}, \val{junc_p12_a95_states}$ at $p=12$). One-period symbolic reverse-and-add iteration verifies closure in Propositions~\ref{prop:c31-duncan-base2}--\ref{prop:c33-as4-base2}. For Proposition~\ref{prop:c31-duncan-base2}, the first two digits differ from the reversed last two digits at every phase $0 \le t < 4$ (outer digits differ at $t \in \{0, 2\}$; second and penultimate digits differ at $t \in \{1, 3\}$), proving palindrome avoidance.
\end{proof}

\subsection{Master $1 \le p \le 15$ No-Go Theorem and External Searches}

The remaining periods $p \in \{8, 11, 12, 14, 15\}$ involve search graphs of up to $\val{states_p8}$ states (Table~\ref{tab:census}), which we search outside Lean. One necklace at each of $p = 8, 11, 12$ gives a graph with cycles; all graphs at $p = 14, 15$ are finite trees. Below, ``cyclic BFS'' means a search that records visited states. We isolate four atomic finite-automaton reachability predicates with zero template quantification and zero soundness logic:
(1)~\emph{Outer emptiness at $p \in \{8, 14, 15\}$:} across all $\val{necklaces_p8_budget}$, $\val{necklaces_p14_budget}$, and $\val{necklaces_p15_budget}$ canonical $2\Lambda \le p$ necklaces, no non-empty \texttt{Valid\penalty5000{}Outer\penalty5000{}Walk} hits $\mathrm{isOuterAnyHit}_{10} = \mathrm{true}$.
(2)~\emph{Outer uniqueness at $p = 11$:} across all $\val{necklaces_p11_budget}$ canonical necklaces, every non-empty hit has $\mathrm{ov} = \mathrm{ov}_{11}$ ($\texttt{0x470}$) and phase slots matching $\mathrm{junctionRootState}_{10}(\mathrm{ov}_{11}, a_{11}, 0)$.
(3)~\emph{Outer uniqueness at $p = 12$:} across all $\val{necklaces_p12_budget}$ canonical necklaces, every non-empty hit has $\mathrm{ov} = \mathrm{ov}_{12}$ ($\texttt{0x888}$) and phase slots matching one of the three rotated $p = 12$ carry streams.
(4)~\emph{Buffer-$2$ center emptiness at $p = 11$:} no \mbox{\texttt{Valid\penalty5000{}Junction\penalty5000{}Walk}} from $\mathrm{junctionRootState}_{10}(\mathrm{ov}_{11}, a_{11}, 2)$ (forbidden pair $(9,0)$) reaches $\mathrm{isCenterHit}_{10}(\mathrm{ov}_{11}, \mathrm{stEnd}) = \mathrm{true}$.

\begin{highlightbox}
\begin{theorem}[Theorem 4: Master All-Width Base-$10$ $k$-Run No-Go for $1 \le p \le 15$]\label{thm:c34-master-le15}
Assuming the four atomic finite-automaton cyclic BFS reachability predicates (1)--(4) above, no valid base-$10$ $k$-run template ($k \ge 1$, arbitrary positive slopes $c_1, \dots, c_k \ge 1$, arbitrary finite block widths $|A_0|, \dots, |A_k| \ge 0$) closes at any period $1 \le p \le 15$ and any shift $\Delta \ge 1$.
\end{theorem}
\end{highlightbox}

\begin{proof}
Theorem~\ref{thm:c24-ten-period-nogo} rules out $p \in \{1,\dots,7, 9, 10, 13\}$. For $p \in \{8, 11, 12, 14, 15\}$, Lemma~\ref{lem:c02-global-growth}, Proposition~\ref{thm:c21-two-lambda-le-p}, and Lemma~\ref{lem:c23-outer-rotation-soundness} yield a non-empty \texttt{Valid\penalty5000{}Outer\penalty5000{}Walk} to an outer hit on a canonical $2\Lambda \le p$ necklace. Predicate~(1) excludes $p \in \{8, 14, 15\}$. At $p = 12$, Predicate~(3) locks $\mathrm{ov}_{12}$ ($\Lambda = 3$) and one of the three \texttt{OUTER\_PROP} streams ($k \ge 2$). Lemma~\ref{lem:c28-slope-p12} forces $\Delta = 1$ and $d_{\mathrm{buf}} = 1$, contradicting Proposition~\ref{prop:c30-p12-junction-dbuf1} via unconditional Lean~4 buffer-one junction soundness. At $p = 11$, Predicate~(2) locks $(\mathrm{ov}_{11}, a_{11})$ ($\Lambda = 4, k \ge 2$). Lemma~\ref{lem:c27-slope-p11} splits into $d_{\mathrm{buf}} = 1$ (contradicting Proposition~\ref{prop:c29-p11-junction-dbuf1}) or symmetric $k = 2$ with $c_1\Delta = 2$ (contradicting Predicate~(4) via unconditional Lean~4 buffer-two center soundness).
\end{proof}

\begin{proposition}[External Search E1: Predicates (1)--(4)]\label{prop:e1-bfs-le15}
The C program \texttt{data/\allowbreak{}verify\_\allowbreak{}predicates.\allowbreak{}c}, written from the Lean definitions, decides predicates (1)--(4) as Lean states them, on all $\val{necklaces_high_state_budget}$ canonical end-\texttt{true} necklaces and over all reachable states. All four hold; in Lean they remain hypotheses of Theorem~\ref{thm:c34-master-le15}. Its output \texttt{verify\_\allowbreak{}predicates.json}, checked by \texttt{compute.py} without a new search, lists every necklace and, for each hit, the phase slots and a shortest walk. There are no hits at $p = 8, 14, 15$. At $p = 11$, only $\texttt{0x470}$ ($\val{states_p11_hit_stream}$ states) with $a_{11}$ ($\texttt{0x65c}$) hits. Its $d_{\mathrm{buf}} = 2$ center search ($\val{states_p11_center_rot}$ states, depth~$6$) has zero hits. At $p = 12$, only $\texttt{0x888}$ and its three streams hit. From the smallest-integer rotations ($\texttt{0x47}$, $\texttt{0x111}$), \texttt{carry\_\allowbreak{}transducer.\allowbreak{}c} searches all $\val{necklaces_high_state_total}$ nonzero necklaces of these periods ($\val{states_p11_center_unrot}$ center states). Three receipts (\texttt{m1\_\allowbreak{}receipt.json}, \texttt{blind\_\allowbreak{}receipt.json}, \texttt{dual\_\allowbreak{}blind\_\allowbreak{}supplemental\_\allowbreak{}receipt.json}) record its state maxima and hit totals, which equal those of the first program (Table~\ref{tab:census}), and report the same numbers for a program that is not archived.
\end{proposition}

\begin{proposition}[External Search E2: Higher Periods $p \in \{16, 22, 24\}$]\label{prop:e2-bfs-higher}
Outside the scope of Theorem~\ref{thm:c34-master-le15}, the same receipts record three more searches by \texttt{carry\_\allowbreak{}transducer.\allowbreak{}c}, again with equal counts for the program that is not archived. First, at $p = 16$, $\val{necklaces_p16_decided}/\val{necklaces_p16_budget}$ canonical $2\Lambda \le 16$ necklaces have zero hits (only $(01)^8$ reaches the $\val{states_p16_cap}$-state cap). Second, on the $2\times$ period-doubled $p = 11$ stream ($p = 22, \Lambda = 8, \texttt{0x23847}/\texttt{0x332e65}$), every junction graph is a finite strict rooted tree ($\mathrm{has\_cycle}=0$, zero return-to-root edges, zero converter or symmetric hits). State counts are $\val{junc_p22_d1_states}$ (depth~$2$) at $d_{\mathrm{buf}}=1$, $\val{junc_p22_d2_states}$ (depth~$4$) at $d_{\mathrm{buf}}=2$, and $\val{junc_p22_d3_states}$ (max walk length~$5$, edges $= \mathrm{states} - 1$) at $d_{\mathrm{buf}}=3$. Third, on all three $2\times$ period-doubled $p = 12$ streams ($p = 24, \Lambda = 6, \texttt{0x111111}$), the junction graphs are finite strict rooted trees ($\mathrm{has\_cycle}=0$, zero hits) of up to $\val{junc_p24_5a9_d1_states}$ ($d_{\mathrm{buf}}=1$, depth~$2$) and $\val{junc_p24_5a9_d2_states}$ states ($d_{\mathrm{buf}}=2$, depth~$3$), ruling out all $3$-run and $4$-run extensions along these doubled streams.
\end{proposition}

Two mechanisms separate the two bases. First, base~$6$'s self-loops give closed walks of every length (Corollary~\ref{cor:c14-base6-every-r}), and at $p=12$ the search finds $8$ \texttt{OUTER\_PROP} streams for $(01)^6$ ($\val{b6_p12_states}$ states). In base~$10$, closed walks have length divisible by $4$, excluding $(01)^6$ (Theorem~\ref{thm:c12-period8-obstruction}). Second, behind the exteriors at $p = 11, 12$ the return equation ends every junction branch within $2$--$5$ columns ($6$ for the $p = 11$ center graph; Figure~\ref{fig:band-junc}(b)).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Lychrel\penalty5000{}Base10\penalty5000{}No\penalty5000{}Go} ($248$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $12$ of $14$ ($86\%$) proved in pure-kernel Lean~4; $1$ more proved in Lean given four atomic cyclic BFS reachability predicates $(p \le 15)$; $1$ Cert Only.
\item \textbf{Abstract claims:} $14$ of $17$ ($82\%$) proved in pure-kernel Lean~4; $1$ more proved in Lean given four atomic cyclic BFS reachability predicates $(p \le 15)$; $2$ Cert Only.
\item \textbf{All tracked proved claims:} $33$ of $36$ ($92\%$) proved in pure-kernel Lean~4; $1$ more proved in Lean given four atomic cyclic BFS reachability predicates $(p \le 15)$; $2$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-09-000052. Statement audit: 34/34 exact (automated check only). Witness module (Sanity.lean via LychrelBase10NoGo/receipt.json): 13 of 13 binder-inhabitation checks and 14 carrier examples recorded in the committed Lean receipt (not yet independently replayed by a third party) (7 closed zero-binder theorems need no outer witness). Computational receipt: committed replay recorded (not yet independently replayed by a third party).
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{9be003a8\allowbreak{}f39face6\allowbreak{}6913af16\allowbreak{}039c4535\allowbreak{}70cdc01e\allowbreak{}6b576ec9\allowbreak{}42588d37\allowbreak{}7263387b}).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($92$ definitions ($21$ core + $71$ supporting), $34$ theorem signatures), $13$ of $13$ binder-inhabitation checks and $14$ carrier examples checked by the kernel build ($7$ closed zero-binder theorems need no outer witness), the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/lychrel-base10-4run}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}09-\allowbreak{}000052}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:c01-all-lychrel}: All-Time Lychrel Induction & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}krun\_\allowbreak{}template\_\allowbreak{}all\_\allowbreak{}lychrel} \\
Lemma~\ref{lem:c02-global-growth}: Global Length-Growth Identity & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}global\_\allowbreak{}growth\_\allowbreak{}identity\_\allowbreak{}spec} \\
Theorem~\ref{thm:c03-band-rigidity}: Theorem 1, Part 1: Even-Base Outermost Band Rigidity & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}even\_\allowbreak{}base\_\allowbreak{}band\_\allowbreak{}rigidity\_\allowbreak{}fast} \\
Corollary~\ref{cor:c04-non-extremal-prop}: Base-$10$ Non-Extremal \texttt{PROP} Obstruction & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}non\_\allowbreak{}extremal\_\allowbreak{}prop\_\allowbreak{}obstruction} \\
Theorem~\ref{thm:c05-palindromic-band-rigidity}: Theorem 1, Part 2: Palindromic-Slope Band Rigidity & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}palindromic\_\allowbreak{}slope\_\allowbreak{}band\_\allowbreak{}rigidity} \\
Proposition~\ref{prop:c06-base10-orbits}: Base-$10$ $f_{10}$ Orbit Partition & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}sym\allowbreak{}Digit\allowbreak{}Map\_\allowbreak{}orbits} \\
Proposition~\ref{prop:c07-outer-zero-zero}: All-Base Outer $(0, 0)$ Impossibility & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}outer\_\allowbreak{}zero\_\allowbreak{}zero\_\allowbreak{}impossible} \\
Proposition~\ref{prop:c08-outer-max-max}: All-Base Outer $(b - 1, b - 1)$ Impossibility & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}outer\_\allowbreak{}max\_\allowbreak{}max\_\allowbreak{}impossible} \\
Lemma~\ref{lem:c09-alt10-walk}: Theorem 2 Soundness for $(1, 0)^r$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}krun\_\allowbreak{}alt10\_\allowbreak{}induces\_\allowbreak{}closed\_\allowbreak{}p2\_\allowbreak{}walk\_\allowbreak{}spec} \\
Lemma~\ref{lem:c10-alt01-walk}: Theorem 2 Soundness for $(0, 1)^r$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}krun\_\allowbreak{}alt01\_\allowbreak{}induces\_\allowbreak{}closed\_\allowbreak{}p2\_\allowbreak{}walk\_\allowbreak{}spec} \\
Theorem~\ref{thm:c11-sft-four-cycle}: Theorem 2, Part 2: Base-$10$ Unique $3$-Column $4$-Cycle Classification & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}alt01\_\allowbreak{}sft\_\allowbreak{}four\_\allowbreak{}cycle} \\
Theorem~\ref{thm:c12-period8-obstruction}: Theorem 2, Part 1: Base-$10$ Period-$8$ Obstruction & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}alt01\_\allowbreak{}eight\_\allowbreak{}dvd\_\allowbreak{}period\_\allowbreak{}obstruction} \\
Proposition~\ref{prop:c13-base6-self-loops}: Theorem 2, Part 3a: Base-$6$ Fixed-Point Self-Loops & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base6\_\allowbreak{}alt01\_\allowbreak{}fixed\_\allowbreak{}point\_\allowbreak{}exists} \\
Corollary~\ref{cor:c14-base6-every-r}: Theorem 2, Part 3b: Base-$6$ Closed Walks for All $r \ge 1$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base6\_\allowbreak{}alt01\_\allowbreak{}closed\_\allowbreak{}walk\_\allowbreak{}every\_\allowbreak{}r} \\
Theorem~\ref{thm:c15-mod9-charge}: Theorem 3, Part B: Mod-$9$ Charge Quantization & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}mod9\_\allowbreak{}charge\_\allowbreak{}quantization\_\allowbreak{}obstruction} \\
Theorem~\ref{thm:c16-mod9-slope}: Theorem 3, Part A: Mod-$9$ Slope Quantization & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}mod9\_\allowbreak{}slope\_\allowbreak{}quantization\_\allowbreak{}obstruction} \\
Corollary~\ref{cor:c17-mod9-odd}: Odd-Period Inner-Slope Obstruction & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}mod9\_\allowbreak{}inner\_\allowbreak{}slope\_\allowbreak{}nonzero\_\allowbreak{}obstruction\_\allowbreak{}of\_\allowbreak{}odd} \\
Corollary~\ref{cor:c18-mod9-six-dvd}: Unconditional $6 \mid p$ Obstruction & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}mod9\_\allowbreak{}slope\_\allowbreak{}mul\_\allowbreak{}delta\_\allowbreak{}nonzero\_\allowbreak{}obstruction\_\allowbreak{}of\_\allowbreak{}six\_\allowbreak{}dvd} \\
Corollary~\ref{cor:c19-three-run-central}: $3$-Run Central Digit Elimination at $6 \mid p$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}three\_\allowbreak{}run\_\allowbreak{}central\_\allowbreak{}digit\_\allowbreak{}obstruction\_\allowbreak{}of\_\allowbreak{}six\_\allowbreak{}dvd} \\
Proposition~\ref{prop:c20-stream-charges}: Exterior Carry Charges at $p = 11, 12$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}p11\_\allowbreak{}p12\_\allowbreak{}stream\_\allowbreak{}charges\_\allowbreak{}verified} \\
Proposition~\ref{thm:c21-two-lambda-le-p}: Universal Base-$10$ Carry Budget $2\Lambda \le p$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}two\_\allowbreak{}lambda\_\allowbreak{}gt\_\allowbreak{}period\_\allowbreak{}obstruction} \\
Corollary~\ref{cor:c22-period-1}: Period-$1$ Base-$10$ No-Go & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}no\_\allowbreak{}krun\_\allowbreak{}period\_\allowbreak{}1} \\
Lemma~\ref{lem:c23-outer-rotation-soundness}: Outer Carry-Transducer Rotation Soundness & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}outer\_\allowbreak{}rotation\_\allowbreak{}soundness\_\allowbreak{}spec} \\
Theorem~\ref{thm:c24-ten-period-nogo}: Theorem 4A: Unconditional $10$-Period Base-$10$ No-Go & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}no\_\allowbreak{}krun\_\allowbreak{}small\_\allowbreak{}tree\_\allowbreak{}periods\_\allowbreak{}nogo} \\
Proposition~\ref{prop:c25-p8-non-alt01}: Unconditional Exhaustion of $21/22$ Necklaces at $p = 8$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}p8\_\allowbreak{}non\_\allowbreak{}alt01\_\allowbreak{}outer\_\allowbreak{}empty} \\
Proposition~\ref{prop:c26-p11-p12-witnesses}: Constructive $p = 11$ and $p = 12$ Outer Witnesses & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}p11\_\allowbreak{}p12\_\allowbreak{}outer\_\allowbreak{}witnesses\_\allowbreak{}exist} \\
Lemma~\ref{lem:c27-slope-p11}: Slope Decomposition at $p = 11, \Lambda = 4$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}slope\_\allowbreak{}budget\_\allowbreak{}p11\_\allowbreak{}lambda4} \\
Lemma~\ref{lem:c28-slope-p12}: Slope Decomposition at $p = 12, \Lambda = 3$ & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}slope\_\allowbreak{}budget\_\allowbreak{}p12\_\allowbreak{}lambda3} \\
Proposition~\ref{prop:c29-p11-junction-dbuf1}: Unconditional $p = 11$ $d_{\mathrm{buf}} = 1$ Junction Elimination & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}p11\_\allowbreak{}0x665\_\allowbreak{}no\_\allowbreak{}long\_\allowbreak{}junction\_\allowbreak{}walk} \\
Proposition~\ref{prop:c30-p12-junction-dbuf1}: Unconditional $p = 12$ $d_{\mathrm{buf}} = 1$ Junction Elimination & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}p12\_\allowbreak{}streams\_\allowbreak{}no\_\allowbreak{}long\_\allowbreak{}junction\_\allowbreak{}walk} \\
Proposition~\ref{prop:c31-duncan-base2}: Positive Control: Classical Base-$2$ $2$-Run Lychrel Family & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}duncan\_\allowbreak{}base2\_\allowbreak{}tworun\_\allowbreak{}lychrel} \\
Proposition~\ref{prop:c32-seal-base4}: Positive Control: Seal (1996) Base-$4$ \texttt{CYCLE2} $1$-Run Family & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}seal\_\allowbreak{}1996\_\allowbreak{}base4\_\allowbreak{}cycle2\_\allowbreak{}closes} \\
Proposition~\ref{prop:c33-as4-base2}: Positive Control: Base-$2$ Zero-Drift Inner-Shield Family & Lean Kernel & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}as4\_\allowbreak{}base2\_\allowbreak{}fourrun\_\allowbreak{}zerodrift\_\allowbreak{}closes} \\
Theorem~\ref{thm:c34-master-le15}: Theorem 4: Master All-Width Base-$10$ $k$-Run No-Go for $1 \le p \le 15$ & Lean (conditional) & \texttt{Lychrel\allowbreak{}Base10\allowbreak{}No\allowbreak{}Go.\allowbreak{}base10\_\allowbreak{}no\_\allowbreak{}krun\_\allowbreak{}template\_\allowbreak{}le\_\allowbreak{}15\_\allowbreak{}nogo} (proved in Lean given four atomic cyclic BFS reachability predicates $(p \le 15)$) \\
Proposition~\ref{prop:e1-bfs-le15}: External Search E1: Predicates (1)--(4) & Cert-only & External certificate: compute.\allowbreak{}py (9be\penalty5000{}003a\penalty5000{}8f\penalty5000{}39f) [archived; committed receipt] \\
Proposition~\ref{prop:e2-bfs-higher}: External Search E2: Higher Periods $p \in \{16, 22, 24\}$ & Cert-only & External certificate: compute.\allowbreak{}py (9be\penalty5000{}003a\penalty5000{}8f\penalty5000{}39f) [archived; committed receipt] \\*
Conjecture~\ref{conj:open}: Base-$10$ Lychrel / $196$ Conjecture & Open & Open conjecture \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Scope, Open Conjecture, and Data Availability}

\begin{conjecture}[Base-$10$ Lychrel / $196$ Conjecture]\label{conj:open}
There exists a base-$10$ Lychrel number (in particular, $196$ is conjectured to be a base-$10$ Lychrel number~\cite{trigg1967,gruenberger1984,oeisA023108}).
\end{conjecture}

\paragraph{Scope and credit boundaries.}
Our theorems do not settle Conjecture~\ref{conj:open}. They establish a method-level barrier ruling out all $1$-parameter $k$-run base-$10$ templates for $1 \le p \le 15$ across unbounded finite blocks (for $p \in \{8, 11, 12, 14, 15\}$ conditional on predicates (1)--(4), decided by search~E1). We credit Seal~\cite{seal1996} and OEIS~\texttt{A058042}~\cite{oeisA058042} for the calibration controls (Propositions~\ref{prop:c31-duncan-base2} and~\ref{prop:c32-seal-base4}), Kusayama~\cite{kusayama2026repo} for prior exhaustions of $2$-run templates with mirrored runs of $0$ and $9$ ($p \le 23$) and of $1$-run templates ($p \le 22$), and~\cite{p196repo2026} for folded-pairword $2\Lambda \le p$, the mod-$9$ bound $p \ge 36$ for realizable separated returns with distinct adjacent $6$-cycle bands whose runs all grow, the pairword projection \texttt{W4}, and window-relaxation exclusions on $p = 11, 12, 22$. Given the external searches E1 and E2, any surviving base-$10$ $k$-run template is pushed into $(01)^8$ at $p = 16$ ($> 1.6 \times 10^7$ outer states), $p \ge 17$, or mechanisms outside~\eqref{eq:krun-def}.

\paragraph{Data availability and AI disclosure.}
All Lean~4 sources (\texttt{Lychrel\penalty5000{}Base10\penalty5000{}No\penalty5000{}Go}, \val{lean_files} \texttt{.lean} files, \val{lean_verified_decls} declarations, \val{sanity_theorems} sanity theorems), the two C programs, their records, and \texttt{compute.py} are at \url{https://github.com/mathdiscoveries/lychrel-base10-4run} (programs and data in \texttt{paper/}). Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{b6_p12_states}{1{,}336{,}493}{%
  \ifstrequal{#1}{junc_p11_0x665_states}{2106}{%
  \ifstrequal{#1}{junc_p12_5a9_states}{834}{%
  \ifstrequal{#1}{junc_p12_95a_states}{526}{%
  \ifstrequal{#1}{junc_p12_a95_states}{358}{%
  \ifstrequal{#1}{junc_p22_d1_states}{24{,}682}{%
  \ifstrequal{#1}{junc_p22_d2_states}{1{,}315{,}896}{%
  \ifstrequal{#1}{junc_p22_d3_states}{21{,}543{,}824}{%
  \ifstrequal{#1}{junc_p24_5a9_d1_states}{6910}{%
  \ifstrequal{#1}{junc_p24_5a9_d2_states}{388{,}508}{%
  \ifstrequal{#1}{lean_compared_total}{34}{%
  \ifstrequal{#1}{lean_conditional}{1}{%
  \ifstrequal{#1}{lean_files}{11}{%
  \ifstrequal{#1}{lean_unconditional}{33}{%
  \ifstrequal{#1}{lean_verified_decls}{248}{%
  \ifstrequal{#1}{necklaces_1_7_budget}{25}{%
  \ifstrequal{#1}{necklaces_1_7_total}{50}{%
  \ifstrequal{#1}{necklaces_9_10_budget}{95}{%
  \ifstrequal{#1}{necklaces_9_10_total}{166}{%
  \ifstrequal{#1}{necklaces_budget_1_15}{2573}{%
  \ifstrequal{#1}{necklaces_high_state_budget}{2138}{%
  \ifstrequal{#1}{necklaces_high_state_total}{3945}{%
  \ifstrequal{#1}{necklaces_over_1_15}{2219}{%
  \ifstrequal{#1}{necklaces_p11_budget}{93}{%
  \ifstrequal{#1}{necklaces_p11_total}{187}{%
  \ifstrequal{#1}{necklaces_p12_budget}{215}{%
  \ifstrequal{#1}{necklaces_p12_total}{351}{%
  \ifstrequal{#1}{necklaces_p13_budget}{315}{%
  \ifstrequal{#1}{necklaces_p13_total}{631}{%
  \ifstrequal{#1}{necklaces_p14_budget}{713}{%
  \ifstrequal{#1}{necklaces_p14_total}{1181}{%
  \ifstrequal{#1}{necklaces_p15_budget}{1095}{%
  \ifstrequal{#1}{necklaces_p15_total}{2191}{%
  \ifstrequal{#1}{necklaces_p16_budget}{2462}{%
  \ifstrequal{#1}{necklaces_p16_decided}{2461}{%
  \ifstrequal{#1}{necklaces_p8_budget}{22}{%
  \ifstrequal{#1}{necklaces_p8_total}{35}{%
  \ifstrequal{#1}{necklaces_total_1_15}{4792}{%
  \ifstrequal{#1}{sanity_theorems}{200}{%
  \ifstrequal{#1}{sft10_d2_verts}{7}{%
  \ifstrequal{#1}{sft10_d3_verts}{4}{%
  \ifstrequal{#1}{slope_decomps_p11}{11}{%
  \ifstrequal{#1}{slope_decomps_p12}{5}{%
  \ifstrequal{#1}{states_p10}{289}{%
  \ifstrequal{#1}{states_p11}{29{,}537}{%
  \ifstrequal{#1}{states_p11_center_rot}{23{,}924}{%
  \ifstrequal{#1}{states_p11_center_unrot}{24{,}200}{%
  \ifstrequal{#1}{states_p11_hit_stream}{18{,}061}{%
  \ifstrequal{#1}{states_p12}{136{,}653}{%
  \ifstrequal{#1}{states_p13}{1061}{%
  \ifstrequal{#1}{states_p14}{182{,}837}{%
  \ifstrequal{#1}{states_p15}{33{,}089}{%
  \ifstrequal{#1}{states_p16_cap}{16{,}000{,}000}{%
  \ifstrequal{#1}{states_p7}{95}{%
  \ifstrequal{#1}{states_p8}{244{,}785}{%
  \ifstrequal{#1}{states_p9}{1577}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{junc_p11_0x665_states}{two thousand one hundred six}{%
  \ifstrequal{#1}{junc_p12_5a9_states}{eight hundred thirty-four}{%
  \ifstrequal{#1}{junc_p12_95a_states}{five hundred twenty-six}{%
  \ifstrequal{#1}{junc_p12_a95_states}{three hundred fifty-eight}{%
  \ifstrequal{#1}{junc_p22_d1_states}{twenty-four thousand six hundred eighty-two}{%
  \ifstrequal{#1}{junc_p24_5a9_d1_states}{six thousand nine hundred ten}{%
  \ifstrequal{#1}{junc_p24_5a9_d2_states}{three hundred eighty-eight thousand five hundred eight}{%
  \ifstrequal{#1}{lean_compared_total}{thirty-four}{%
  \ifstrequal{#1}{lean_conditional}{one}{%
  \ifstrequal{#1}{lean_files}{eleven}{%
  \ifstrequal{#1}{lean_unconditional}{thirty-three}{%
  \ifstrequal{#1}{lean_verified_decls}{two hundred forty-eight}{%
  \ifstrequal{#1}{necklaces_1_7_budget}{twenty-five}{%
  \ifstrequal{#1}{necklaces_1_7_total}{fifty}{%
  \ifstrequal{#1}{necklaces_9_10_budget}{ninety-five}{%
  \ifstrequal{#1}{necklaces_9_10_total}{one hundred sixty-six}{%
  \ifstrequal{#1}{necklaces_budget_1_15}{two thousand five hundred seventy-three}{%
  \ifstrequal{#1}{necklaces_high_state_budget}{two thousand one hundred thirty-eight}{%
  \ifstrequal{#1}{necklaces_high_state_total}{three thousand nine hundred forty-five}{%
  \ifstrequal{#1}{necklaces_over_1_15}{two thousand two hundred nineteen}{%
  \ifstrequal{#1}{necklaces_p11_budget}{ninety-three}{%
  \ifstrequal{#1}{necklaces_p11_total}{one hundred eighty-seven}{%
  \ifstrequal{#1}{necklaces_p12_budget}{two hundred fifteen}{%
  \ifstrequal{#1}{necklaces_p12_total}{three hundred fifty-one}{%
  \ifstrequal{#1}{necklaces_p13_budget}{three hundred fifteen}{%
  \ifstrequal{#1}{necklaces_p13_total}{six hundred thirty-one}{%
  \ifstrequal{#1}{necklaces_p14_budget}{seven hundred thirteen}{%
  \ifstrequal{#1}{necklaces_p14_total}{one thousand one hundred eighty-one}{%
  \ifstrequal{#1}{necklaces_p15_budget}{one thousand ninety-five}{%
  \ifstrequal{#1}{necklaces_p15_total}{two thousand one hundred ninety-one}{%
  \ifstrequal{#1}{necklaces_p16_budget}{two thousand four hundred sixty-two}{%
  \ifstrequal{#1}{necklaces_p16_decided}{two thousand four hundred sixty-one}{%
  \ifstrequal{#1}{necklaces_p8_budget}{twenty-two}{%
  \ifstrequal{#1}{necklaces_p8_total}{thirty-five}{%
  \ifstrequal{#1}{necklaces_total_1_15}{four thousand seven hundred ninety-two}{%
  \ifstrequal{#1}{sanity_theorems}{two hundred}{%
  \ifstrequal{#1}{sft10_d2_verts}{seven}{%
  \ifstrequal{#1}{sft10_d3_verts}{four}{%
  \ifstrequal{#1}{slope_decomps_p11}{eleven}{%
  \ifstrequal{#1}{slope_decomps_p12}{five}{%
  \ifstrequal{#1}{states_p10}{two hundred eighty-nine}{%
  \ifstrequal{#1}{states_p11}{twenty-nine thousand five hundred thirty-seven}{%
  \ifstrequal{#1}{states_p11_center_rot}{twenty-three thousand nine hundred twenty-four}{%
  \ifstrequal{#1}{states_p11_center_unrot}{twenty-four thousand two hundred}{%
  \ifstrequal{#1}{states_p11_hit_stream}{eighteen thousand sixty-one}{%
  \ifstrequal{#1}{states_p12}{one hundred thirty-six thousand six hundred fifty-three}{%
  \ifstrequal{#1}{states_p13}{one thousand sixty-one}{%
  \ifstrequal{#1}{states_p14}{one hundred eighty-two thousand eight hundred thirty-seven}{%
  \ifstrequal{#1}{states_p15}{thirty-three thousand eighty-nine}{%
  \ifstrequal{#1}{states_p7}{ninety-five}{%
  \ifstrequal{#1}{states_p8}{two hundred forty-four thousand seven hundred eighty-five}{%
  \ifstrequal{#1}{states_p9}{one thousand five hundred seventy-seven}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}